\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Euclidean distortion of finite subsets of Lp at fixed finite exponents}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}
\newcommand{\HH}{\mathcal H}
\newcommand{\diff}{\partial}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ip}[2]{\langle #1,#2\rangle_\pi}
\newcommand{\en}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\title{Euclidean distortion of finite subsets of $L_p$\\
at fixed finite exponents}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every fixed $1\le p<\infty$, the largest Euclidean distortion of
an $n$-point subset of $L_p$ is of order
$(\log n)^{|1/2-1/p|}$. This answers the finite-exponent part of a
question of Naor and Ren. For $1<p<\infty$ we compare two graph
Dirichlet forms on $L_p$-valued functions by factoring through
the square root of a single graph Laplacian. Below exponent two an
obstacle argument permits the choice of edge lengths subject to a local
mass constraint. Above two we construct edge lengths by integrating
Hellinger distances between rows of squared resolvents. The row entropy
of the resolvent controls the total mass of these lengths, and a
reverse martingale estimate controls the associated Riesz transform.
The endpoint $p=1$ follows from the theorem of Chang, Naor and Ren.
\end{abstract}

\section{Introduction}

For a finite metric space $(M,d)$ let $c_2(M)$ denote the infimum of
the numbers $C\ge1$ for which there is a map $F$ into a real Hilbert
space satisfying
\[
 d(x,y)\le\|F(x)-F(y)\|\le C d(x,y)\qquad(x,y\in M).
\]
For $1\le p<\infty$ we use the real space $L_p=L_p([0,1],dt)$
with its norm metric and set
\[
 c_2^n(L_p)=\sup\{c_2(M): M\subset L_p,\ 2\le |M|\le n\}.
\]
Every finite Hilbert image can be realized isometrically in $L_2$.
Indeed, after translating one point to zero, identify its linear span
with a Euclidean space and use normalized indicators of disjoint intervals.
All logarithms are natural unless a base is specified. The notation
$A\lesssim_p B$ allows a multiplicative constant depending only on $p$.

\begin{theorem}\label{thm:main}
For every real $1\le p<\infty$ there exist constants
$0<b_p\le B_p<\infty$ such that for every integer $n\ge2$,
\[
 b_p(\log n)^{|1/2-1/p|}
 \le c_2^n(L_p)\le B_p(\log n)^{|1/2-1/p|}.
\]
\end{theorem}

Naor and Ren posed the nonlinear Lewis problem in
\cite[Question~1.3]{NR}. Theorem~\ref{thm:main} concerns its fixed
finite exponents. The lower bounds are known
\cite[(1.5)]{NR}. We include elementary examples in
Section~\ref{sec:lower}. At $p=1$ the upper bound is due to
Chang, Naor and Ren \cite[Theorem~20]{CNR}. Their negative type
theorem also gives an $O(\sqrt{\log n})$ bound for $1<p<2$.
For $2<p<\infty$, Naor and Ren established an
$O_p(\sqrt{\log n}\log\log n)$ bound for $n\ge3$
\cite[Theorem~1.1]{NR}. The new assertion here is the upper bound
at every $1<p<\infty$ with $p\ne2$.

We first describe the two roles played by the edge lengths in the proof.
On a finite set $V$ orient each unordered pair $e=\{x,y\}$ arbitrarily
and write $\diff_e f=f(x)-f(y)$. For nonnegative pair weights $A$ put
\[
 \en_A(f)=\sum_e A_e\|\diff_e f\|^2 .
\]
For scalar functions the norm is the absolute value. Write $D\preceq B$
if $\en_D(f)\le\en_B(f)$ for every real $f$ on $V$. In particular, the
supports of the two systems of weights may be disjoint.

\begin{theorem}\label{thm:comparison}
Let $N=|V|\ge2$, $1<p<\infty$ and $D\preceq B$. For every map
$f\colon V\to L_p$,
\begin{equation}\label{eq:comparison}
 \en_D(f)\lesssim_p(\log N)^{|1-2/p|}\en_B(f).
\end{equation}
\end{theorem}

Choose a positive vertex measure $\pi$ and let $H$ be the square root
of the $B$-Laplacian relative to $\pi$. We estimate a scalar gradient
$\diff_e f/\rho_e$ in the measure $D_e\rho_e^2$. At exponent two the
lengths $\rho_e$ cancel and the resulting squared norm is bounded by
$\|Hf\|_2^2$. At an exponent below two, the same norm comparison holds
if the mass of the edges at each vertex is bounded by its $\pi$-mass.
We will choose the lengths in this estimate to be actual $L_p$
distances. At an exponent above two we construct a different family of
lengths whose total edge mass is controlled by the total vertex mass
times $\log N$. The construction works simultaneously for all
$D\preceq B$. Duality on the $B$-edges lets us use one comparison in
each direction. The only logarithmic factor comes from changing the
exponent on the edge space with the second family of lengths.

\subsection*{From energy to distances}
We recall the separation argument for the Euclidean distortion
criterion of Linial, London and Rabinovich \cite{LLR}. Given nonzero
distances $d_e$ between distinct vertices, suppose that for every
$D\preceq B$ one has
\begin{equation}\label{eq:duality}
 \sum_e D_e d_e^2\le C^2\sum_e B_e d_e^2
\end{equation}
with the same $C\ge1$. Then $c_2(V,d)\le C$. Indeed the cone of
squared Hilbert distances consists of sums of vectors
$(|\diff_e g|^2)_e$ over scalar functions $g$. It is closed, since
after fixing one vertex at the origin we can recover the Gram matrix
of the remaining images continuously by polarization. If the cone
missed the compact box $\prod_e[d_e^2,C^2d_e^2]$, strict separation
would give a functional nonnegative on the cone and strictly negative
throughout the box. Write its coefficients as $B-D$ using the positive
and negative parts. The cone condition says $D\preceq B$, and taking
the maximum over the box contradicts \eqref{eq:duality}. This proves
the criterion. Applied to Theorem~\ref{thm:comparison} it gives the
upper bound in Theorem~\ref{thm:main} for $1<p<\infty$.

\section{An obstacle estimate below exponent two}\label{sec:obstacle}

We can assume the graph of the positive $B$-weights is connected.
Indeed one can increase all the weights by an arbitrarily small
positive number and pass to the limit in \eqref{eq:comparison}.
Write $m=\sum_x\pi_x$, with $\pi_x>0$ for all $x$. Norms on vertices
use this measure. Define
\[
 (Lf)(x)=\pi_x^{-1}\sum_{y\ne x} B_{xy}(f(x)-f(y)),
 \qquad H=L^{1/2},\qquad R_t=(I+tL)^{-1}\quad(t\ge0).
\]
Here $L$ is positive semidefinite and self-adjoint in $\ell_2(\pi)$.
In particular
\[
 \ip{Hf}{Hg}=\ip{f}{Lg}=\sum_e B_e\diff_e f\,\diff_e g .
\]
The kernel of $H$ consists of the constants. We write $H^\dagger$
for its inverse on their orthogonal complement, extended by zero
on the constants. Edge sums with weights omit edges of weight zero.

The following lemma uses the obstacle method of Chen, Jiang, Li and Li
\cite{CJLL}. See also Wang \cite{W} for normalized graphs and
Ba\~nuelos, Hormozi and Volberg \cite{BHV} for related operator
estimates. We give the proof for two arbitrary forms under
$D\preceq B$. The incidence condition in the lemma is what permits
us to discard the edges touching the support of the obstacle correction.

\begin{lemma}\label{lem:low}
Suppose $D\preceq B$, $\rho_e>0$ on the support of $D$, and
$\sum_{e\ni x}D_e\rho_e^2\le\pi_x$ for every $x$. If $1<q<2$, then
\begin{equation}\label{eq:low}
 \sum_e D_e\rho_e^2
 \left|\frac{\diff_e f}{\rho_e}\right|^q
 \le \frac{2}{q-1}\|Hf\|_q^q.
\end{equation}
\end{lemma}

\begin{proof}
The matrices $R_t$ are stochastic. They preserve constants, and
if $(I+tL)v\ge0$, evaluating at a minimum shows $v\ge0$.
For $t>0$ a zero minimum would propagate to every neighbor and
hence to the whole graph. Applying this to the coordinate vectors
on the right gives strict positivity of the entries of $R_t$.
On each eigenspace, scalar integration yields
\[
 H=c\int_0^\infty (I-R_t)t^{-3/2}\dd t,\qquad
 c^{-1}=\int_0^\infty\frac{v^{-1/2}}{1+v}\dd v .
\]
Consequently $\ip{a}{Hb}\ge0$ whenever
$(a_x-a_y)(b_x-b_y)\ge0$ for all $x,y$. In fact, reversibility gives
\[
 \ip{a}{(I-R_t)b}
 =\frac12\sum_{x,y}\pi_x R_t(x,y)(a_x-a_y)(b_x-b_y).
\]

Fix $\lambda>0$ and choose $u$ minimizing
\[
 \tfrac12\ip{u-f}{H(u-f)}+\lambda\sum_x\pi_x|u_x|.
\]
The objective is continuous and coercive. Write $h=Hf$ and $b=H(f-u)$.
The one-sided derivatives in coordinate $x$ give $|b_x|\le\lambda$,
with $b_x=\lambda\operatorname{sgn}(u_x)$ whenever $u_x\ne0$.
Thus $(b_x-b_y)(u_x-u_y)\ge0$ on every pair. As a result
$\ip{b}{h-b}=\ip{b}{Hu}\ge0$ and
\begin{align*}
 \|b\|_2^2&\le 2\ip{b}{h}-\|b\|_2^2\\
 &\le\sum_x\pi_x\big(h_x^2-(|h_x|-\lambda)_+^2\big).
\end{align*}
The last inequality maximizes $2a h_x-a^2$ over $|a|\le\lambda$.

The edges touching $\{u\ne0\}$ have total $D_e\rho_e^2$ mass
at most $\pi\{u\ne0\}\le\|b\|_2^2/\lambda^2$. On the remaining
edges $\diff_e f=\diff_e(f-u)$, so their $D$-energy is bounded
by $\en_B(f-u)=\|b\|_2^2$. We conclude that
\[
 \sum_e D_e\rho_e^2
 \min\left\{\lambda^2,\left|\frac{\diff_e f}{\rho_e}\right|^2\right\}
 \le 2\|b\|_2^2 .
\]
Integrate with weight $\lambda^{q-3}\dd\lambda$ over $(0,\infty)$.
For a scalar $a$, the integrals of $\min\{\lambda^2,a^2\}$ and
$a^2-(|a|-\lambda)_+^2$ with this weight are respectively
$2|a|^q/[q(2-q)]$ and $2|a|^q/[q(q-1)(2-q)]$, by splitting at $|a|$.
This proves \eqref{eq:low}.
\end{proof}

\section{Lengths from the entropy of the resolvent}\label{sec:entropy}

Let $K_t=R_t^2$, where the square denotes matrix multiplication.
For probability rows $a,b$ use the Hellinger distance
$\HH(a,b)=(\sum_z(\sqrt{a_z}-\sqrt{b_z})^2)^{1/2}$.
For $e=\{x,y\}$ define
\begin{equation}\label{eq:w}
 \HH_e(K_t)=\HH(K_t(x,\cdot),K_t(y,\cdot)),\qquad
 w_e=\int_0^\infty\HH_e(K_t)^2\dd t .
\end{equation}
The length used for large exponents will be $\sqrt{w_e}$.

The following transitions will be useful twice. For $0\le t\le s$
and $s>0$ let
\begin{equation}\label{eq:transition}
 U_{t,s}=R_sR_t^{-1}=\frac ts I+\left(1-\frac ts\right)R_s,
 \qquad Q_{t,s}=U_{t,s}^2.
\end{equation}
Both are stochastic and self-adjoint on $\ell_2(\pi)$.
They are functions of $L$ and hence commute.
In particular $K_t Q_{t,s}=K_s$, and both families obey the
composition rule, for instance $Q_{t,s}Q_{s,v}=Q_{t,v}$.
Hellinger distance decreases when both rows are multiplied by
the same stochastic matrix. Indeed Cauchy--Schwarz in each column
shows that the affinity $\sum_z\sqrt{a_z b_z}$ increases.
Thus $t\mapsto\HH_e(K_t)$ is nonincreasing.

\begin{lemma}\label{lem:entropy}
For every pair $e$, $0<w_e<\infty$. For any $D\preceq B$,
\begin{equation}\label{eq:entropy}
 \sum_e D_e w_e\le \tfrac14 m\log N .
\end{equation}
\end{lemma}

\begin{proof}
Consider the weighted sum of row entropies
\[
 S(t)=-\sum_{x,z}\pi_x R_t(x,z)\log R_t(x,z).
\]
It lies between zero and $m\log N$. In the following calculation
logarithms of matrices are taken entrywise. The two identities
\[
 R'_t=-LK_t,\qquad tLK_t=R_t-K_t
\]
explain the use of squared resolvents in \eqref{eq:w}.
For a matrix $P$ write $P_z=P(\cdot,z)$. For $t>0$ the rows
are strictly positive and have constant sum, so
\begin{align*}
 S'(t)
 &=\sum_z\ip{L(K_t)_z}{\log (R_t)_z}\\
 &\ge \sum_z\ip{L(K_t)_z}{\log (K_t)_z}.
\end{align*}
Indeed the difference between the two sums equals
\[
 \frac1t\sum_{x,z}\pi_x
 \big(R_t(x,z)-K_t(x,z)\big)
 \big(\log R_t(x,z)-\log K_t(x,z)\big)\ge0 .
\]
Cauchy--Schwarz applied to $u^{-1/2}$ on the interval with endpoints
$a,b>0$ gives
$(a-b)(\log a-\log b)\ge4(\sqrt a-\sqrt b)^2$.
Expanding the form of $L$ and using $D\preceq B$ on the square
roots of the columns, we obtain
\[
 S'(t)\ge4\sum_e B_e\HH_e(K_t)^2
       \ge4\sum_e D_e\HH_e(K_t)^2 .
\]
Integration proves \eqref{eq:entropy}. Taking $D=B$ gives
finiteness on all $B$-edges. For every other pair use the triangle
inequality along a fixed $B$-path and Cauchy--Schwarz. Positivity
follows from continuity at $K_0=I$.
\end{proof}

\section{Two bounds for squared resolvents}

The transitions in \eqref{eq:transition} allow a finite version of
Rota's martingale argument \cite{Rota} at an arbitrary list of times.

\begin{lemma}\label{lem:rota}
Let $0<t_1<\dots<t_J$ and let $h$ be a real function on $V$.
For $a>1$ and $r>2$ we have
\begin{align}
 \left\|\max_{1\le j\le J}|K_{t_j}h|\right\|_a
 &\lesssim_a\|h\|_a,\label{eq:max}\\
 \left\|\left(\sum_{j<J}|(K_{t_j}-K_{t_{j+1}})h|^2\right)^{1/2}\right\|_r
 &\lesssim_r\|h\|_r .\label{eq:square}
\end{align}
The estimate \eqref{eq:max} holds also for $R_{t_j}$.
\end{lemma}

\begin{proof}
Start an inhomogeneous Markov chain $X_0,\ldots,X_J$
with law $\pi/m$ and transitions $U_{t_{j-1},t_j}$, where $t_0=0$.
Each marginal has law $\pi/m$. The transition from $0$ to $j$ is
$R_{t_j}$ by composition. This matrix is reversible, so
\begin{align*}
 M_j&=\E[h(X_0)\mid X_j,\ldots,X_J]=(R_{t_j}h)(X_j),\\
 \E[M_j\mid X_0]&=(K_{t_j}h)(X_0).
\end{align*}
The variables $M_J,\ldots,M_0$ form a martingale ending at $h(X_0)$.
Conditional Jensen applied to the maximum norm and to the Euclidean
norm of the differences reduces \eqref{eq:max} and \eqref{eq:square}
to the finite martingale estimates below. Replacing the probability
$\pi/m$ by $\pi$ scales both sides equally.

Let $Z_0,\ldots,Z_k$ be a finite real martingale on a finite
probability space. For $Z^*=\max_i|Z_i|$, the disjoint events
of first crossing a level give
\[
 \lambda\Pr(Z^*>\lambda)
 \le \E\big[|Z_k|\ind_{\{Z^*>\lambda\}}\big].
\]
Integrating against $a\lambda^{a-2}\dd\lambda$ and applying
H\"older gives $\|Z^*\|_a\le a\|Z_k\|_a/(a-1)$.
Next put $b_i=Z_i-Z_{i-1}$ and $S_i^2=\sum_{l=1}^i b_l^2$.
The mean value theorem gives
\[
 S_i^r-S_{i-1}^r\lesssim_r S_{i-1}^{r-2} b_i^2+|b_i|^r .
\]
Taking expectations in the first term, the martingale property
allows us to replace $b_i^2$ by $Z_i^2-Z_{i-1}^2$.
Summation by parts and the monotonicity of $S_i$ then give
\[
 \sum_i \E[S_{i-1}^{r-2} b_i^2]\le\E[S_k^{r-2}Z_k^2].
\]
For the other term use
\[
 |x+y|^r-|x|^r-r|x|^{r-2}xy\ge c_r|y|^r .
\]
For $y\ne0$ divide by $|y|^r$. The resulting function of $x/y$
is strictly positive by strict convexity, continuous, and tends to
infinity at both ends by the second order expansion of $|x|^r$.
Taking $x=Z_{i-1}$ and $y=b_i$ and summing expectations gives
$\sum_i\E|b_i|^r\lesssim_r\E|Z_k|^r$.
Consequently
\[
 \|S_k\|_r^r
 \lesssim_r \|S_k\|_r^{r-2}\|Z_k\|_r^2+\|Z_k\|_r^r
\]
by H\"older. This proves $\|S_k\|_r\lesssim_r\|Z_k\|_r$.

Finally $R_t=\int_0^1 K_{ut}\dd u$, as one sees on each eigenspace.
Applying \eqref{eq:max} at the times $ut_j$ and using Minkowski
proves the maximal estimate for $R_t$.
\end{proof}

\section{A weighted Riesz estimate above exponent two}\label{sec:large}

\begin{lemma}\label{lem:high}
Let $D\preceq B$, let $\pi$ be any positive vertex measure and
let $w_e$ be defined by \eqref{eq:w}. For $2<r<\infty$,
\begin{equation}\label{eq:high}
 \sum_e D_e w_e
 \left|\frac{\diff_e f}{\sqrt{w_e}}\right|^r
 \lesssim_r \|Hf\|_r^r .
\end{equation}
\end{lemma}

The proof combines a Hilbert space estimate with a pointwise bound
in terms of a sum of positive averages. We localize this sum by
using the same set of vertices at every scale.

\begin{proof}
Write $\nu_e=D_e w_e$. Fix $u>0$ and a finite consecutive range of
integers $j_0\le j\le j_1$ and set $t_j=u2^j$. For any family
$g=(g_j)$ of real vertex functions put
\[
 F=\sum_j\sqrt{t_j}\,K_{t_j}g_j,\qquad
 Tg(e)=\frac{\diff_e F}{\sqrt{w_e}},\qquad A=\sum_j g_j^2.
\]
We first prove that, uniformly in $u$ and the range of indices,
\begin{equation}\label{eq:synth}
 \|Tg\|_{\ell_r(\nu)}\lesssim_r\|\sqrt A\|_r.
\end{equation}

\paragraph{Two elementary bounds.}
Since $D\preceq B$,
\begin{equation}\label{eq:l2}
 \|Tg\|_{\ell_2(\nu)}^2\le\|HF\|_2^2
 \lesssim \sum_j\|g_j\|_2^2 .
\end{equation}
For the second inequality expand in an orthonormal eigenbasis of $L$.
On each positive eigenvalue $\lambda$ use Cauchy--Schwarz and
\[
 \sum_j\frac{t_j\lambda}{(1+t_j\lambda)^4}\lesssim1 ,
\]
by summing geometric series on either side of $t_j\lambda=1$.
The constant eigenvector has zero contribution.

We also have
\begin{equation}\label{eq:row}
 |Tg(e)|^2\le 4\sum_j
 \big((K_{t_j}g_j^2)(x)+(K_{t_j}g_j^2)(y)\big).
\end{equation}
Indeed for probability rows $a,b$ and a real vector $v$ we can factor
$a_z-b_z=(\sqrt{a_z}-\sqrt{b_z})(\sqrt{a_z}+\sqrt{b_z})$ to get
\[
 \left|\sum_z(a_z-b_z)v_z\right|
 \le\HH(a,b)\left(2\sum_z(a_z+b_z)v_z^2\right)^{1/2}.
\]
Apply this with the two rows of $K_{t_j}$ and $v=g_j$.
Cauchy--Schwarz in $j$ now gives \eqref{eq:row}, since by
monotonicity and \eqref{eq:w}
\[
 \sum_j t_j\HH_e(K_{t_j})^2
 \le 2\sum_j\int_{t_j/2}^{t_j}\HH_e(K_t)^2\dd t\le2w_e.
\]

\paragraph{Localization.}
Define a nonnegative function on vertices by
\[
 \Theta=\sum_j(I+2R_{t_j}+K_{t_j})g_j^2 .
\]
We claim
\begin{equation}\label{eq:theta}
 \|\Theta\|_{r/2}\lesssim_r\|A\|_{r/2}.
\end{equation}
To prove this take a nonnegative test function $v$.
Self-adjointness and positivity give
\[
 \ip{\Theta}{v}
 \le \ip{A}{v+2\max_j R_{t_j}v+\max_j K_{t_j}v}.
\]
Apply H\"older and Lemma~\ref{lem:rota} at exponent $r/(r-2)$
and use duality.

Fix $\alpha>0$ and put $G=\{x:\Theta(x)\le\alpha^2\}$ and
$g_j^0=g_j\ind_G$. The key point is that
\begin{equation}\label{eq:good}
 \left\|\sum_j K_{t_j}(g_j^0)^2\right\|_\infty\le\alpha^2
\end{equation}
on the entire vertex set. To see this, consider the functions
\[
 V_i=\sum_{j\ge i}Q_{t_i,t_j}(g_j^0)^2 .
\]
By \eqref{eq:transition}, $Q_{t_i,t_j}$ is bounded entrywise by
$I+2R_{t_j}+K_{t_j}$ when $j\ge i$. Therefore
$V_i\le\Theta\le\alpha^2$ on $G$.
At $x\notin G$ the immediate contribution vanishes. Thus
$V_{j_1}(x)=0$, and for $i<j_1$ the composition rule gives
\[
 V_i(x)=(Q_{t_i,t_{i+1}}V_{i+1})(x).
\]
Since $Q_{t_i,t_{i+1}}$ is stochastic, backward induction shows
$V_i\le\alpha^2$ everywhere. Applying $K_{t_{j_0}}$ to
$V_{j_0}$ proves \eqref{eq:good}.

Combining \eqref{eq:row} and \eqref{eq:good} gives
$|Tg^0|\le\sqrt{8}\,\alpha$. Apply \eqref{eq:l2} to $g-g^0$
and use Chebyshev's inequality to obtain
\[
 \nu\{e:|Tg(e)|>4\alpha\}
 \lesssim \alpha^{-2}\sum_x\pi_x A(x)\ind_{\{\Theta(x)>\alpha^2\}}.
\]
Integrate against $\alpha^{r-1}\dd\alpha$. Since $r>2$, the integral
of $\alpha^{r-3}$ up to $\sqrt{\Theta(x)}$ equals
$\Theta(x)^{r/2-1}/(r-2)$. Thus
\begin{align*}
 \|Tg\|_{\ell_r(\nu)}^r
 &\lesssim_r\sum_x\pi_x A(x)\Theta(x)^{r/2-1}\\
 &\le C_r\|A\|_{r/2}\|\Theta\|_{r/2}^{r/2-1}
 \lesssim_r\|A\|_{r/2}^{r/2},
\end{align*}
where we used H\"older and \eqref{eq:theta}. This proves
\eqref{eq:synth}.

\paragraph{Recovery of the gradient.}
Take $h=Hf$ and $g_j=(K_{t_j}-K_{2t_j})h$. Apply
\eqref{eq:square} to the times from $t_{j_0}$ through $2t_{j_1}$.
Together with \eqref{eq:synth} this gives
$\|Tg\|_{\ell_r(\nu)}\lesssim_r\|h\|_r$.
Integrate these edge vectors over $1\le u\le2$ with measure
$\dd u/u$. Minkowski gives the same bound up to a constant.
The substitution $t=u2^j$ joins consecutive intervals in the
integral of $F$. As $j_0\to-\infty$ and $j_1\to\infty$ its limit is
\[
 \int_0^\infty\sqrt{t}\,K_t(K_t-K_{2t})h\,\frac{\dd t}{t}
 =\gamma H^\dagger h,
\]
where
\[
 \gamma=\int_0^\infty
 \frac{(1+v)^{-2}-(1+2v)^{-2}}{\sqrt v\,(1+v)^2}\dd v .
\]
Indeed the constant eigenspace contributes zero. On each eigenspace
with eigenvalue $\lambda>0$ substitute $v=t\lambda$.
The scalar integral converges absolutely and $0<\gamma<\infty$.
There are only finitely many eigenspaces, so convergence holds
in every norm used here. The integrated edge vectors therefore
converge to $\gamma\diff_e(H^\dagger Hf)/\sqrt{w_e}$.
As $H^\dagger Hf$ differs from $f$ by a constant, this proves
\eqref{eq:high}.
\end{proof}

\section{Changing the exponent on the edge space}\label{sec:compare}

We first record a duality statement on the $B$-edges. Let
$\sigma_e>0$ there and define
\[
 J_\sigma f(e)=\frac{\diff_e f}{\sigma_e},
 \qquad \mu_e=B_e\sigma_e^2.
\]
If $1<s<\infty$ and $\|J_\sigma g\|_{\ell_s(\mu)}
\le C_s\|Hg\|_s$ for all real $g$, then
\begin{equation}\label{eq:reverse}
 \|Hf\|_{s'}\le 2 C_s\|J_\sigma f\|_{\ell_{s'}(\mu)},
 \qquad s'=\frac{s}{s-1}.
\end{equation}
Indeed take $g=H^\dagger v$, so $Hg=v-\bar v$ with
$\bar v=m^{-1}\sum_x\pi_x v_x$. We have
\[
 \ip{Hf}{v}=\ip{Hf}{Hg}
 =\langle J_\sigma f,J_\sigma g\rangle_\mu .
\]
Use H\"older and $\|v-\bar v\|_s\le2\|v\|_s$ and take the
supremum over $\|v\|_s\le1$. The identity of forms here uses
the weights $B$ that define $H$.

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
We may assume the values $f_x\in L_p$ are distinct.
Indeed, for $\eps>0$ one may first replace them by
$(f_x,\eps e_x)$ in the $\ell_p$ sum of $L_p$ and $\ell_p^N$,
where $e_x$ denotes a distinct coordinate unit vector. This sum
embeds isometrically in $L_p$ by using half the interval for the
first space and disjoint equal subintervals of the other half for
the coordinates, with the appropriate normalizations. Let
$\eps\downarrow0$ after the estimate. As explained above, we
may also assume $B$ is connected.

Set $d_e=\|\diff_e f\|_p$, $E_B=\en_B(f)$ and $E_D=\en_D(f)$.
Suppose $E_D>0$ since the other case is immediate.
For each choice of $\pi$ below put
\[
 Y=\sum_x\pi_x\|(Hf)_x\|_p^p .
\]
We apply scalar estimates at exponent $p$ to the real functions
$x\mapsto f_x(z)$ and integrate in $z\in[0,1]$. Representatives
of the finitely many functions may be fixed once and for all.
Every measure, matrix and weight is independent of $z$.

\smallskip
\noindent\emph{The case $p>2$.}
Take $\pi_x=\sum_{e\ni x} B_e d_e^2$. It is positive and has total
mass $m=2E_B$. Lemma~\ref{lem:low} on the $B$-edges themselves,
with $\rho_e=d_e$ and $q=p/(p-1)$, applies with equality in the
incidence condition. By \eqref{eq:reverse} with $\sigma_e=d_e$,
\[
 Y\lesssim_p\sum_e B_e d_e^2
       \frac{\|\diff_e f\|_p^p}{d_e^p}=E_B .
\]
Using Lemma~\ref{lem:high} with the original $D$ gives
\[
 \sum_e D_e w_e\left(\frac{d_e}{\sqrt{w_e}}\right)^p\lesssim_p Y .
\]
H\"older on the edge space of mass $\sum_e D_e w_e$ followed by
Lemma~\ref{lem:entropy} yields
\[
 E_D\lesssim_p Y^{2/p}(m\log N)^{1-2/p}
 \lesssim_p E_B(\log N)^{1-2/p}.
\]

\smallskip
\noindent\emph{The case $1<p<2$.}
Take $\pi_x=\sum_{e\ni x}D_e d_e^2+E_D/N$, so that $m=3E_D$.
Now Lemma~\ref{lem:low} with $\rho_e=d_e$ gives $E_D\lesssim_p Y$.
Apply Lemma~\ref{lem:high} on the $B$-edges themselves at
$r=p/(p-1)$, followed by \eqref{eq:reverse} with $\sigma_e=\sqrt{w_e}$.
H\"older and Lemma~\ref{lem:entropy} for $B\preceq B$ give
\begin{align*}
 Y&\lesssim_p \sum_e B_e w_e
             \left(\frac{d_e}{\sqrt{w_e}}\right)^p\\
 &\le E_B^{p/2}\left(\sum_e B_e w_e\right)^{1-p/2}
 \lesssim_p E_B^{p/2}(E_D\log N)^{1-p/2}.
\end{align*}
Divide the resulting bound for $E_D$ by $E_D^{1-p/2}$ and raise
to the power $2/p$. This gives
$E_D\lesssim_p E_B(\log N)^{2/p-1}$.

At $p=2$ integrate the scalar form comparison directly.
This completes the proof.
\end{proof}

\section{The endpoint and matching lower bounds}\label{sec:lower}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $1<p<\infty$ apply Theorem~\ref{thm:comparison} to the inclusion
of an $N$-point subset of $L_p$ and use \eqref{eq:duality}.
Taking square roots gives the asserted upper bound since $N\le n$.
The implicit constant can be enlarged so that the distortion bound
is at least one also at $N=2$.

For $p=1$ we use the theorem of Chang, Naor and Ren
\cite[Theorem~20, p.~14]{CNR}, which gives the upper bound
$O(\sqrt{\log N})$ for every $N$-point subset of $\ell_1$.
To pass to our model, let $f_x\in L_1$ for $x\in V$.
For each nonempty proper subset $A$ of $V$ define
\[
 c_A=\int_0^1
 \left(\min_{x\in A}f_x(z)-\max_{y\notin A} f_y(z)\right)_+\dd z .
\]
Each integrand is measurable and bounded by a sum of absolute
values of the given functions. It is the length of the set of
thresholds $t$ for which $\{x:f_x(z)>t\}=A$. The length of the
thresholds separating two real values is their absolute difference.
Summing over cuts and integrating shows that
$x\mapsto(c_A\ind_A(x))_A$ realizes all $L_1$ distances isometrically
in finite dimensional $\ell_1$.

For the lower bounds we work inside finite dimensional $\ell_p$,
which isometrically embeds in $L_p$ using normalized indicators
of disjoint intervals.

\smallskip
\noindent\emph{The cube for $1\le p\le2$.}
Set $k=\lfloor\log_2 n\rfloor$. For any Hilbert map $F$ on
$\{-1,1\}^k$, with uniform signs $\eps$ and $\eps^{(i)}$ obtained by
flipping sign $i$, one has
\[
 \E\|F(\eps)-F(-\eps)\|^2
 \le\sum_{i=1}^k\E\|F(\eps)-F(\eps^{(i)})\|^2.
\]
Expand $F$ in the orthonormal basis of sign monomials
$\prod_{i\in S}\eps_i$. Orthogonality and the dimension count
give the basis property. The squared norm of each coefficient
enters with factor $4\ind_{\{|S|\text{ odd}\}}$ on the left and
$4|S|$ on the right. Noncontraction on antipodes and the Lipschitz
bound $C$ on edges give $4k^{2/p}\le4kC^2$, as required.

\smallskip
\noindent\emph{Iterated quadrilaterals for $p>2$.}
For $n\ge4$ set $k=\lfloor\log_4 n\rfloor$ and $\delta=k^{-1/p}$.
Start with an edge of length one between two points on the first
coordinate axis. At each of $k$ stages, for every current edge
with endpoints $a,b$ and length $l$, choose a fresh unit coordinate
vector $v$ and insert
\[
 z_\pm=\frac{a+b}{2}\pm\frac{\delta l}{2}v .
\]
Use different new coordinates for different edges and keep all
previous points. Replace the edge by the four edges joining its
ends to $z_+$ and $z_-$. All points are distinct and the number
of points is $2+2(4^k-1)/3\le4^k$. Every level $j$ edge has length
$r^j$ with $r=(1+\delta^p)^{1/p}/2$. Each inserted pair is at
distance $\delta l$.

For any noncontracting Hilbert map with Lipschitz constant $C$,
let $A_j$ be the sum of squared image lengths of the level $j$ edges.
In a Hilbert quadrilateral the sum of the squared sides exceeds
or equals the sum of the squared diagonals. Their difference is
four times the squared distance between the diagonal midpoints.
Using the old edge and the new pair as diagonals gives
\[
 A_{j+1}\ge A_j+\delta^2(4r^2)^j,\qquad
 A_k\le C^2(4r^2)^k\le C^2 e^{2/p}.
\]
Here $4r^2=(1+1/k)^{2/p}\ge1$, so $C\ge e^{-1/p}k^{1/2-1/p}$.
For $2\le n<4$ the lower bound follows from $c_2^n(L_p)\ge1$
after adjusting the constant.
\end{proof}

\paragraph{AI disclosure and formal verification.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI's Codex, using GPT models, developed the proof, prepared
the manuscript and conducted internal mathematical checks.
Separate work with Lean~4 and Mathlib concerns selected intermediate
estimates. No complete formal verification of either theorem is
claimed. The proofs here are independent of that work.

\end{document}